\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={There is no symmetric configuration 59-8},pdfauthor={John Tripodo},pdfsubject={Unrestricted symmetric configuration nonexistence}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\title{There is no symmetric configuration $59_8$}
\author{John Tripodo}
\thanks{ORCID: \href{https://orcid.org/0009-0006-9180-4953}{0009-0006-9180-4953}.}
\date{22 November 2026}

\begin{document}

\begin{abstract}
A symmetric configuration $v_k$ is an incidence structure with $v$ points and $v$ lines,
$k$ points on every line and $k$ lines through every point, in which two points lie on at
most one common line. For $v=k^2-k+3$ (deficiency two), the leave graph joins two distinct
points exactly when they are not collinear. It is $2$-regular, as is the dual leave graph
joining distinct lines that do not meet. We show that
the incidence matrix intertwines the adjacency matrices of these two graphs, and derive from
this a short list of exact necessary conditions on the cycle lengths: integral block
moments, a periodicity condition and cross-moment identities. For $v=59$, $k=8$ these
conditions exclude every cycle structure except a single $59$-cycle, which is ruled out by an
elementary argument modulo $353$ that uses only the integrality of the incidence matrix. Hence
no configuration $59_8$ exists. No cyclicity or automorphism is assumed. The $59_8$ case is
listed as undecided in the 2014 tables of Davydov, Faina, Giulietti, Marcugini and Pambianco.
All arguments are elementary. The finite part is a small exhaustive computation, and the
complete proof, including the finite part, has been formalized and checked in the Lean~4 proof
assistant.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{symmetric configuration} $v_k$ consists of $v$ points and $v$ lines such that every
line contains $k$ points, every point is on $k$ lines, and two distinct points are on at most
one common line. Equivalently, it is a $v\times v$ matrix $A$ with entries in $\{0,1\}$, all
row and column sums equal to $k$, and no all-ones $2\times 2$ submatrix. Counting the points
collinear with a fixed point gives $v\ge k^2-k+1$, with equality exactly for projective planes
of order $k-1$; the integer $d=v-(k^2-k+1)$ is the \emph{deficiency}. The existence problem for
$v_k$ has a long history (see Gropp~\cite{Gropp} and the tables of Davydov et
al.~\cite{DFGMP}); for each $k$ it is open only for finitely many $v$, and the smallest
deficiencies are the hardest cases.

For deficiency one, $v=k^2-k+2$, Philbrook and Peet~\cite{PP} exclude several parameter sets,
among them $58_8$. For deficiency two, Philbrook and Peet~\cite{PP}
proved that the ``non-intersection'' structure decomposes into cycles whose number must be
odd (apart from the Pappus configuration $9_3$). The tables of~\cite{DFGMP} distinguish two questions: Table~6.1 already excludes
a \emph{cyclic} $59_8$ configuration, whereas Table~7.1 leaves the unrestricted
$59_8$ existence question undecided. Our theorem settles the latter.

This is not the first unrestricted deficiency-two nonexistence result:
Kaski and \"Osterg{\aa}rd~\cite{KO} proved nonexistence of $33_6$ by exhaustive search.
The Levi graph of a hypothetical $59_8$ configuration would be an
$8$-regular bipartite graph on $118$ vertices, of girth six, with excess four
over the bipartite Moore bound $2(1+7+7^2)=114$.
Filipovski~\cite{Filipovski} studied the cycle structure and spectra of
bipartite graphs of excess four; his stated exclusions do not cover
degree eight and girth six. Tactical block decompositions of symmetric
configurations had also been studied by Funk, Labbate and
Napolitano~\cite{FLN}. Finally, the determinant and local quadratic-form
techniques applied by Franceti\'c, Herke and Horsley~\cite{FHH} to
\emph{symmetric pair coverings} are a relevant methodological precursor;
the covering excess and configuration leave obey different Gram identities.
Here the parameter-specific advance is the combination of exact
block-incidence restrictions with the elementary integral obstruction at
$353$, without any automorphism assumption.

\begin{theorem}\label{thm:main}
There is no symmetric configuration $59_8$. Equivalently, there is no $59\times 59$ matrix
with entries in $\{0,1\}$, exactly eight ones in each row and column, and no all-ones
$2\times 2$ submatrix.
\end{theorem}

The proof does not assume any automorphism. Section~\ref{sec:general} develops necessary
conditions valid for every deficiency-two configuration; Section~\ref{sec:59} applies them to
$59_8$. The finite verification is described in Section~\ref{sec:computation} and the
formalization in Section~\ref{sec:lean}.

\section{Necessary conditions at deficiency two}\label{sec:general}

Throughout, $A$ is the incidence matrix of a symmetric configuration $v_k$ with $k\ge 4$ and
$v=k^2-k+3$; rows index lines and columns index points (the roles are symmetric). Let $I$ and
$J$ be the identity and all-ones matrices.

\subsection{The leave graphs and the Gram identities}
Two distinct rows share at most one column. A fixed row has $k$ ones, and each of its columns
contains $k-1$ further ones, so the row meets exactly $k(k-1)$ other rows, each in exactly one
column. Since there are $v-1=k(k-1)+2$ other rows, exactly two rows are disjoint from it. Let
$R$ be the adjacency matrix of the graph on rows in which two rows are adjacent when they are
disjoint, and define $C$ on columns in the same way. Both graphs are $2$-regular and simple,
hence disjoint unions of cycles of lengths at least $3$. By construction
\begin{equation}\label{eq:gram}
AA^{\top}=(k-1)I+J-R,\qquad A^{\top}A=(k-1)I+J-C.
\end{equation}

For the adjacency matrix $X$ of a $2$-regular graph define integer matrices $P_n(X)$ by
$P_0=2I$, $P_1=X$ and $P_{n+1}=XP_n-P_{n-1}$. If the graph is a single cycle with vertex set
$\Z/\ell\Z$ and $S$ is the cyclic shift, then $P_n(X)=S^n+S^{-n}$: this holds for $n=0,1$ and is
preserved by the recurrence, since
$(S+S^{-1})(S^n+S^{-n})=S^{n+1}+S^{-(n+1)}+S^{n-1}+S^{-(n-1)}$. Hence on a disjoint union of
cycles every row of $P_n(X)$ sums to $2$, and $P_n(X)_{xx}$ equals $2$ if the length of the
cycle through $x$ divides $n$ and $0$ otherwise.

\begin{lemma}\label{lem:intertwine}
$RA=AC$, and hence $P_n(R)A=AP_n(C)$ for all $n\ge 0$. The row and column leave graphs have the
same multiset $L=(\ell_1,\dots,\ell_c)$ of cycle lengths.
\end{lemma}

\begin{proof}
Using $JA=AJ=kJ$, compute $(AA^{\top})A=(k-1)A+kJ-RA$ and
$A(A^{\top}A)=(k-1)A+kJ-AC$. The two left sides are equal, so $RA=AC$, and induction on the
recurrence gives $P_n(R)A=AP_n(C)$. Therefore
$\operatorname{tr}(P_n(R)AA^{\top})=\operatorname{tr}(AP_n(C)A^{\top})=\operatorname{tr}(P_n(C)A^{\top}A)$.
Put $t_n=\operatorname{tr}P_n(R)$ and $t'_n=\operatorname{tr}P_n(C)$. Using \eqref{eq:gram},
$RP_n=P_{n+1}+P_{n-1}$ and $\mathbf 1^{\top}P_n\mathbf 1=2v$, this identity becomes
$(k-1)t_n-t_{n+1}-t_{n-1}=(k-1)t'_n-t'_{n+1}-t'_{n-1}$ for $n\ge1$. Since $t_0=t'_0=2v$ and
$t_1=t'_1=0$, we get $t_n=t'_n$ for all $n$. Finally $t_n=2\sum_{\ell\mid n}\ell\,c_\ell$, where
$c_\ell$ is the number of row cycles of length $\ell$, and similarly for $t'_n$; strong
induction on $n$ gives $c_\ell=c'_\ell$ for every $\ell$. Neither invertibility of $A$ nor any
spectral theory is used.
\end{proof}

Order rows and columns so that each cycle of $R$ and $C$ occupies a consecutive block of
indices, in cyclic order around the cycle, and the $i$-th row cycle and the $i$-th column
cycle both have length $\ell_i$. Write $A=(A_{ij})$ in the corresponding block form, so
$A_{ij}$ is $\ell_i\times\ell_j$, and let $Z_\ell$ denote the adjacency matrix of the
$\ell$-cycle. Lemma~\ref{lem:intertwine} becomes
\begin{equation}\label{eq:block}
Z_{\ell_i}A_{ij}=A_{ij}Z_{\ell_j}\qquad\text{for all } i,j.
\end{equation}

\begin{lemma}[constant block sums]\label{lem:const}
Each block $A_{ij}$ has constant row sum $u_{ij}$ and constant column sum $v_{ij}$, with
$\ell_iu_{ij}=\ell_jv_{ij}$ and $0\le u_{ij},v_{ij}\le k$. In particular $v_{ij}$ is a multiple
of $\ell_i/\gcd(\ell_i,\ell_j)$.
\end{lemma}

\begin{proof}
Applying \eqref{eq:block} to the all-ones vector $\mathbf 1$ gives $Z_{\ell_i}x=2x$ for
$x=A_{ij}\mathbf 1$, so each entry of $x$ is the average of its two neighbours on the cycle. At a
maximal entry both neighbours are maximal, and the cycle is connected, so $x$ is constant. The column statement follows by
transposition, and counting the ones of $A_{ij}$ in two ways gives $\ell_iu_{ij}=\ell_jv_{ij}$.
\end{proof}

\begin{lemma}[moment identities]\label{lem:moments}
For every row cycle $i$,
\begin{align}
\sum_j \ell_j v_{ij} &= k\,\ell_i, \label{eq:m1}\\
\sum_j \ell_j v_{ij}^2 &= \ell_i(\ell_i+k-3), \label{eq:m2}
\end{align}
and for distinct row cycles $i\neq h$,
\begin{equation}\label{eq:cross}
\sum_j \ell_j v_{ij}v_{hj}=\ell_i\ell_h.
\end{equation}
\end{lemma}

\begin{proof}
\eqref{eq:m1} counts the ones in the rows of cycle $i$. For \eqref{eq:m2}, sum $|r\cap r'|$ over
ordered pairs of rows $r,r'$ in cycle $i$. Each row meets itself in $k$ columns, is disjoint
from its two neighbours on the cycle, and meets the remaining $\ell_i-3$ rows of the cycle once,
giving $\ell_i(k+\ell_i-3)$ in total. Counting instead by columns, a column of column cycle $j$
lies in exactly $v_{ij}$ rows of cycle $i$, giving $\sum_j\ell_jv_{ij}^2$. For \eqref{eq:cross},
rows in different cycles are never disjoint, so every one of the $\ell_i\ell_h$ pairs meets in
exactly one column, and the same double count applies.
\end{proof}

\begin{lemma}[periodicity]\label{lem:period}
Let $a=\ell_i$, $b=\ell_j$ and $g=\gcd(a,b)$, and index the rows of $A_{ij}$ by $\Z/a\Z$. Then
$A_{ij}[r+g,s]=A_{ij}[r,s]$ for all $r,s$.
\end{lemma}

\begin{proof}
Write $X=A_{ij}$. Restricting Lemma~\ref{lem:intertwine} to the block gives
$P_b(Z_a)X=XP_b(Z_b)=X(S^b+S^{-b})=2X$, that is, $X[r+b,s]+X[r-b,s]=2X[r,s]$. Since the
entries are $0$ or $1$, this forces $X[r+b,s]=X[r,s]$. The multiples of $b$ in $\Z/a\Z$ are
exactly the multiples of $g$, so $X[r+g,s]=X[r,s]$.
\end{proof}

\begin{corollary}[periodicity condition]\label{cor:period}
For every row cycle $i$ and every $0<\delta<\ell_i$,
\[
Q_i(\delta)=\sum_{j:\ \gcd(\ell_i,\ell_j)\mid \delta} u_{ij}\ \le\ 1 .
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:period}, the distinct rows $r$ and $r+\delta$ of cycle $i$ have identical
support inside every block $A_{ij}$ with $\gcd(\ell_i,\ell_j)\mid\delta$, so they share at least
$Q_i(\delta)$ columns. Two distinct rows share at most one column.
\end{proof}

\begin{remark}[parity]\label{lem:parity}
The number $c$ of cycles of $R$ is odd. We record this for comparison with~\cite{PP}. The
proof of Theorem~\ref{thm:main} does not use it.
\end{remark}

\begin{proof}
The matrix $(k-1)I+J-R$ has eigenvalue $(k-1)+v-2$ on $\mathbf 1$; eigenvalue $k-3$ on the
$(c-1)$-dimensional space of vectors constant on each cycle and orthogonal to $\mathbf 1$; and
eigenvalues $k-1-2\cos(2\pi t/\ell)$, $1\le t\le \ell-1$, for each cycle of length $\ell$. For
$k=8$ the last product over one cycle equals
$\prod_{t=1}^{\ell-1}(7-2\cos(2\pi t/\ell))=(L_{4\ell}-2)/5=F_{2\ell}^2$, where $F_n$ and $L_n$ are
the Fibonacci and Lucas numbers, since $7=\varphi^4+\varphi^{-4}$. Hence
$\det(AA^{\top})=64\cdot 5^{c-1}\prod_i F_{2\ell_i}^2$. As $\det(AA^{\top})=\det(A)^2$ is a square,
$c$ is odd. (For general $k$ the same conclusion holds; it is Theorem~6.1 of~\cite{PP}. We need
only $k=8$.)
\end{proof}

\section{The case \texorpdfstring{$59_8$}{59-8}}\label{sec:59}

Now let $v=59$ and $k=8$. Lemma~\ref{lem:intertwine} gives a common cycle multiset $L$, a
partition of $59$ into parts $\ge 3$. For
each such $L$ and each cycle length $a\in L$, call a vector $(v_{ij})_j$ \emph{admissible} if it
satisfies Lemma~\ref{lem:const}, \eqref{eq:m1}, \eqref{eq:m2} and Corollary~\ref{cor:period}
(with $u_{ij}=\ell_jv_{ij}/a$).

\begin{proposition}\label{prop:sieve}
There are $29{,}269$ partitions of $59$ into parts $\ge 3$. Exactly fifteen of them admit,
for every cycle length present, a vector satisfying Lemma~\ref{lem:const}, \eqref{eq:m1} and
\eqref{eq:m2}:
\[
59,\ \ 3{+}21{+}35,\ \ 10{+}14{+}35,\ \ 3{+}24{+}32,\ \ 5{+}24{+}30,
\]
\[
3{+}5{+}6{+}15{+}30,\ \
3{+}8{+}12^2{+}24,\ \ 3{+}6^2{+}8{+}12{+}24,
\]
\[
3{+}7{+}14^2{+}21,\ \ 3{+}7^3{+}14{+}21,\ \ 3{+}7^5{+}21,\ \ 3^3{+}5{+}15^3,\ \
3^3{+}5^2{+}10{+}15^2,\ \ 3^3{+}5^4{+}15^2,\ \ 3^8{+}5^7 .
\]
Imposing Corollary~\ref{cor:period} leaves only $59$, $3^3{+}5{+}15^3$ and $3^8{+}5^7$.
\end{proposition}

This is a finite computation, described in Section~\ref{sec:computation}. For each excluded
profile among the fifteen, a cycle length $a$ and shift $\delta$ for which \emph{every} moment
solution gives $Q(\delta)\ge 2$ are:
\[
\begin{array}{ll}
\toprule
\text{profile} & (a,\delta)\\
\midrule
3^3{+}5^4{+}15^2 & (15,5)\\
3{+}5{+}6{+}15{+}30 & (30,15)\\
3{+}7^5{+}21,\ 3{+}7{+}14^2{+}21,\ 3{+}21{+}35 & (21,7)\\
3{+}8{+}12^2{+}24,\ 3{+}6^2{+}8{+}12{+}24 & (8,4)\\
3{+}7^3{+}14{+}21 & (14,7)\\
3{+}24{+}32 & (24,8)\\
5{+}24{+}30 & (24,6)\\
10{+}14{+}35,\ 3^3{+}5^2{+}10{+}15^2 & (10,5)\\
\bottomrule
\end{array}
\]

\paragraph{A worked periodicity certificate.}
Consider $L=3+21+35$ and a row cycle of length $a=21$.
The first two moments admit exactly one column-sum vector
$(v_{i1},v_{i2},v_{i3})=(7,2,3)$, in column-cycle order
$(3,21,35)$. Indeed, $3\cdot7+21\cdot2+35\cdot3=168=8a$,
and $3\cdot7^2+21\cdot2^2+35\cdot3^2=546=a(a+5)$.
The corresponding block row sums are $(1,2,5)$. Since
$\gcd(21,35)=7$ divides $\delta=7$, while $\gcd(21,3)=3$
and $\gcd(21,21)=21$ do not, the two rows at distance $7$
share at least $Q_i(7)=5$ columns. This contradicts the bound
$Q_i(7)\le1$ and excludes the entire profile.

\begin{lemma}\label{lem:mixed}
The profiles $3^8{+}5^7$ and $3^3{+}5{+}15^3$ violate the cross-moment identity \eqref{eq:cross}.
\end{lemma}

\begin{proof}
For $3^8{+}5^7$, consider a row $3$-cycle. In a column
$5$-cycle its block column sum is divisible by $3$, so any
positive value contributes at least $5\cdot3^2=45$ to the
second moment, exceeding $3(3+5)=24$. It must therefore
vanish. Similarly, for a row $5$-cycle, any positive block
column sum on a column $3$-cycle is at least $5$ and
contributes at least $3\cdot5^2=75>5(5+5)=50$.
The supports of the two types of row cycles are disjoint,
so their cross moment is $0\ne 3\cdot5$.

For $3^3{+}5{+}15^3$, the moments and block divisibility
give the following complete support description. A row
$3$-cycle has column sums $1$ on each of the three column
$3$-cycles, $0$ on the column $5$-cycle, and $1$ on
exactly one of the three column $15$-cycles. The row
$5$-cycle has column sum $2$ on the column $5$-cycle,
$0$ on the column $3$-cycles and $1$ on exactly two
column $15$-cycles. For any two row $3$-cycles, their
cross moment already receives $3(1\cdot1)$ from each
of the three column $3$-cycles, for a total of $9$,
which is the required value $3\cdot3$. Hence these row
cycles must choose distinct column $15$-cycles. All three
column $15$-cycles are thus chosen once; one is omitted
by the row $5$-cycle. The row $3$-cycle using the omitted
column has cross moment $0$ with that row $5$-cycle,
contrary to the required value $3\cdot5=15$.
\end{proof}

\begin{lemma}\label{lem:hasse}
The profile $L=(59)$ is impossible.
\end{lemma}

\begin{proof}
After relabelling the rows, $AA^{\top}=G:=7I+J-Z_{59}$ with $A$ an integer matrix. Let
$p=353$. Write $S=\sum_{r=0}^{58}x_r$ for a vector $x$ indexed cyclically.
The equation $Gx=0\bmod p$ has coordinate sum $64S=0\bmod p$,
hence $S=0\bmod p$, and reduces to the recurrence
$x_{r+1}=7x_r-x_{r-1}\bmod p$. It follows that the kernel
has dimension at most two. Define integer vectors $k_1,k_2$
by the least nonnegative residues of this recurrence, starting
with $(x_0,x_1)=(1,0)$ and $(0,1)$ respectively.
In each case the recurrence returns to its initial seeds after
$59$ steps, and $\sum_r x_r=0\bmod353$; these are finite
integer checks. Thus $Gk_1=Gk_2=0\bmod p$, and since
the two seed pairs are independent, the rank is exactly $57$.
The integers $k_i^{\top}Gk_j$ are divisible by $p$, and the
residues $b_{ij}=k_i^{\top}Gk_j/p\bmod p$ give
\[
(b_{ij})=\begin{pmatrix} 69 & 288\\ 288 & 69\end{pmatrix},\qquad
b_{12}^2-b_{11}b_{22}\equiv 170\pmod{353},
\]
and $170$ is not a square modulo $353$
(since $170^{176}\equiv-1\bmod353$). Hence the binary form
$b(c)=b_{11}c_1^2+2b_{12}c_1c_2+b_{22}c_2^2$ is anisotropic over $\mathbb F_{353}$.

Since $\det(A)^2=\det G\equiv 0\pmod p$, the reduction of $A$ is singular, so there is an
integer vector $n\not\equiv 0\pmod p$ with $A^{\top}n\equiv 0\pmod p$. Then
$Gn=A(A^{\top}n)\equiv 0$, so $n=c_1k_1+c_2k_2+pw$ for some integers $c_1,c_2$, not both
divisible by $p$, and an integer vector $w$. Every coordinate of $A^{\top}n$ is divisible by $p$,
so $n^{\top}Gn=|A^{\top}n|^2\equiv 0\pmod{p^2}$. On the other hand $Gk_i\equiv 0\pmod p$ gives
$n^{\top}Gn\equiv (c_1k_1+c_2k_2)^{\top}G(c_1k_1+c_2k_2)=p\,b(c)\pmod{p^2}$. Hence
$b(c)\equiv 0\pmod p$, contradicting anisotropy.
\end{proof}

\begin{remark}
Equivalently, the $353$-adic Hasse invariant of $G$ is $-1$, while that of $MM^{\top}$ is $+1$
for every rational invertible matrix $M$. The argument above needs only the integrality of $A$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:intertwine} a configuration $59_8$ determines a common cycle profile $L$.
Proposition~\ref{prop:sieve} leaves three profiles; Lemma~\ref{lem:mixed}
excludes two and Lemma~\ref{lem:hasse} the third.
\end{proof}

\section{The computation}\label{sec:computation}

Proposition~\ref{prop:sieve} and the modular
computation in Lemma~\ref{lem:hasse} use exact integer arithmetic only:
no floating point, solvers or randomness is used for the proof.
Lemma~\ref{lem:mixed} is now entirely analytic. For each partition and each cycle length $a$ in it, the program
enumerates the multisets of block column sums for each distinct column-cycle length, subject to
the divisibility in Lemma~\ref{lem:const} and the bounds \eqref{eq:m1}--\eqref{eq:m2}, and then
tests Corollary~\ref{cor:period} for every shift. The executable source specifies an exhaustive, deterministic search; run time depends on the Python interpreter and machine.

The proof package supplies two algorithmically distinct implementations
of the row-vector feasibility tests: one uses memoised aggregate states
for the remaining first and second moments, and the other enumerates
block-sum multisets directly. They share the partition generator, so they
are not presented as independent verifications of partition generation.
The integrated fail-closed replay verifies all $29{,}269$ partitions, the
$15$ parity-free moment candidates, all $12$ periodicity witnesses,
the two mixed-case conclusions and the anisotropic kernel at $353$.
It passes under ordinary and optimized Python (\texttt{python -O});
regression tests deliberately corrupt stored certificates. The Lean proof in Section~\ref{sec:lean} instead verifies
the required profile exclusions and the unrestricted nonexistence theorem; it does not assert
each displayed intermediate count. As a nonessential cross-check of Lemma~\ref{lem:hasse}, the $353$-adic
Hasse invariant of $G$ was computed by exact rational diagonalisation and
equals $-1$. Randomly generated rational Gram matrices provided additional
software tests; those randomized tests play no role in the proof.
The equality $\det G=64F_{118}^2$ is checked exactly. The
Python verifier, regression tests, saved certificates, and SHA-256 manifest are available
at \url{https://github.com/jjtripodo-lgtm/symconf59-checker}.
The version used here is commit
\href{https://github.com/jjtripodo-lgtm/symconf59-checker/tree/71db581317719397e01fa182cdce91358a444b0b}{\texttt{71db581317719397e01fa182cdce91358a444b0b}}.

\clearpage
\section{Formal verification}\label{sec:lean}

The complete proof has been formalized in Lean~4 (version 4.31.0-rc1) using the Mathlib
library (revision \texttt{0ed37c92}). The final theorem is
\begin{quote}\small
\texttt{theorem no\_unrestricted\_incidence59 :}\\
\texttt{\ \ $\neg\,\exists$ A : Matrix (Fin 59) (Fin 59) $\mathbb Z$, Incidence59 A}
\end{quote}
where \texttt{Incidence59 A} states exactly the hypotheses of Theorem~\ref{thm:main}: every
entry is $0$ or $1$, every row and every column sums to $8$, and two distinct rows have at most
one common $1$. Nothing else is assumed. The column version of the intersection condition, the
$2$-regularity of both leave graphs, their decomposition into cycles and a cyclic ordering of
each cycle are proved. The formal proof follows the elementary route of this paper:
Lemma~\ref{lem:intertwine} by the trace recurrence, Lemmas~\ref{lem:const} and~\ref{lem:period}
by the averaging and $P_n$ arguments, Lemma~\ref{lem:moments} by double counting, and
Lemma~\ref{lem:hasse} by the modular argument. The formal finite argument uses a complete
partition list and an exact profile-key certificate: weaker local tests reduce the list to
five candidates, two more are rejected by explicit shifted tests, and the remaining profiles
are eliminated in the original incidence model. This certifies the needed exclusion, not every
intermediate enumeration tally in Proposition~\ref{prop:sieve}. The formal finite checks run
in Lean's kernel without \texttt{native\_decide}.
The theorem depends only on Lean's three standard axioms (\texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}). The development comprises about $100$ source
files. The \href{https://github.com/jjtripodo-lgtm/symconf59-checker/tree/71db581317719397e01fa182cdce91358a444b0b/lean}{public Lean project}
is in the \texttt{lean/} directory of the repository and commit given above.
The terminal declaration is in \texttt{Symconf59/Unrestricted59.lean}.

\begin{remark}
The same method (intertwining, block moments, periodicity, cross moments and local invariants)
applies to every deficiency-two parameter set. Applications to $75_9$, $93_{10}$ and
$113_{11}$, where additional structure arguments are needed, will be treated separately.
\end{remark}

\paragraph{Provenance.}
The manuscript text was primarily AI-generated. AI tools assisted with drafting, proof
development and review, checker implementation, and Lean formalization. The author
reports that no part has been checked and understood by a human. The Python replay
and Lean kernel verification provide computational checks.


\begin{thebibliography}{9}
\bibitem{DFGMP} A.~A. Davydov, G.~Faina, M.~Giulietti, S.~Marcugini and F.~Pambianco,
\emph{Tables of parameters of symmetric configurations $v_k$}, arXiv:1312.3837v2 (2014).
\bibitem{Gropp} H.~Gropp, Configurations and their realization, \emph{Discrete Math.}
\textbf{174} (1997), 137--151.
\bibitem{PP} J.~Philbrook and B.~Peet, On the impossibility of certain
$(n^2+n+k)_{n+1}$ configurations, \emph{Involve} \textbf{19} (2026), 297--310;
arXiv:2404.17514.
\bibitem{KO} P.~Kaski and P.~R.~J. \"Osterg{\aa}rd,
There exists no symmetric configuration with $33$ points and line size $6$,
\emph{Australas. J. Combin.} \textbf{38} (2007), 273--277.
\bibitem{Filipovski} S.~Filipovski, On bipartite cages of excess $4$,
\emph{Electron. J. Combin.} \textbf{24} (2017), Paper P1.40.
\bibitem{FLN} M.~Funk, D.~Labbate and V.~Napolitano,
Tactical (de-)compositions of symmetric configurations,
\emph{Discrete Math.} \textbf{309} (2009), 741--747.
\bibitem{FHH} N.~Franceti\'c, S.~Herke and D.~Horsley,
More nonexistence results for symmetric pair coverings,
\emph{Linear Algebra Appl.} \textbf{487} (2015), 43--73.
\end{thebibliography}
\end{document}